\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\title{Content, Gauss's Lemma, Irreducibility Transfer Between $\mathbb{Z}[X]$ and $\mathbb{Q}[X]$, and Eisenstein's Criterion in Lean 4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{GaussEisenstein.lean}, namespace \texttt{GaussEisenstein}, 4,763 lines, 204,381 bytes) establishing the classical factorization and irreducibility theory linking integer polynomials $\mathbb{Z}[X]$ and rational polynomials $\mathbb{Q}[X]$. Working exclusively over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, no \texttt{unsafe} code, and no custom axioms---we machine-check:
(i)~elementary number theory over $\mathbb{N}$ and $\mathbb{Z}$, including primality, Euclid's lemma, existence of prime divisors, list GCD/LCM, binomial coefficients, and prime divisibility $p \mid \binom{p}{k}$ for $0 < k < p$;
(ii)~canonical dense univariate polynomial rings \texttt{PolyZ} over $\mathbb{Z}$ and \texttt{PolyQ} over $\mathbb{Q}$ equipped with trailing-zero trimming, coefficient extensionality, commutative ring laws, convolution multiplication, degree and leading-coefficient calculus, the integral domain property, Horner evaluation, Horner composition, linear shifts, and reciprocal polynomials;
(iii)~canonical non-negative content, primitive parts, and both forms of Gauss's Lemma, culminating in multiplicativity $\operatorname{cont}(fg) = \operatorname{cont}(f)\operatorname{cont}(g)$ for all $f,g \in \mathbb{Z}[X]$;
(iv)~the injective ring embedding $\iota : \mathbb{Z}[X] \hookrightarrow \mathbb{Q}[X]$, denominator clearing, canonical primitive representations unique up to sign, and Gauss's divisibility and factorization transfer lemmas;
(v)~Gauss's irreducibility transfer theorem $\operatorname{Irred}_{\mathbb{Z}}(f) \iff \operatorname{Irred}_{\mathbb{Q}}(\iota(f))$ for primitive $f$ of degree $\ge 1$, together with the Monic Factorization Theorem;
(vi)~the Rational Root Theorem, its monic integer-root corollary, and the irrationality of $\sqrt{m}$ for every non-square $m \in \mathbb{Z}$;
(vii)~Eisenstein's criterion over both $\mathbb{Z}[X]$ and $\mathbb{Q}[X]$, its reciprocal (reverse) variant, linear shift invariance of irreducibility in $\mathbb{Q}[X]$, and the irreducibility of every prime cyclotomic polynomial $\Phi_p(X) = 1 + X + \dots + X^{p-1}$ over $\mathbb{Q}$ and $\mathbb{Z}$; and
(viii)~twelve kernel-verified concrete witnesses, including an exact root classification of $2X^3 + 3X^2 - 1 = (2X - 1)(X + 1)^2$.
All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} and \texttt{Classical.choice}).
\end{abstract}

\section{Introduction}

The bridge between arithmetic in the unique factorization domain $\mathbb{Z}[X]$ and polynomial algebra over the field $\mathbb{Q}[X]$ rests on a tight chain of classical theorems due to Gauss and Eisenstein. Introduced in the \emph{Disquisitiones Arithmeticae}~\cite{gauss1801} and developed into a foundational tool for algebraic number theory~\cite{eisenstein1850}, this theory explains how clearing denominators preserves factorizations, why irreducibility of primitive polynomials coincides over $\mathbb{Z}$ and $\mathbb{Q}$, how rational roots are sharply constrained by extremal coefficients, and why $p$-adic divisibility profiles guarantee irreducibility of whole families such as prime cyclotomic polynomials.

Although polynomial rings over unique factorization domains are widely available in large formal libraries such as Mathlib~\cite{mathlib2020}, building the entire stack from Lean~4's bare core library serves two complementary purposes: it provides a completely self-contained, zero-dependency proof artifact whose trusted computing base is minimal, and it makes every algorithmic and logical detail---canonical representation, convolution arithmetic, prime-divisor selection, denominator clearing, binomial expansion, and reciprocal inversion---explicitly inspectable.

\paragraph{Contributions.}
All results below are formalized in \texttt{GaussEisenstein.lean} (4,763 lines, 204,381 bytes) inside \texttt{namespace GaussEisenstein}, with zero \texttt{import} statements. The principal components are:
\begin{enumerate}
  \item \textbf{Elementary arithmetic} (Section~\ref{sec:nt}): \texttt{IsPrimeNat}, Euclid's lemma over $\mathbb{N}$ and $\mathbb{Z}$, strong-induction prime divisor existence (\texttt{exists\_prime\_dvd}), list-based \texttt{gcdList} and \texttt{lcmList}, factorial and binomial coefficient definitions, and prime divisibility of $\binom{p}{k}$ for $0 < k < p$ (\texttt{IsPrimeNat.dvd\_binom}).
  \item \textbf{Canonical dense polynomials \texttt{PolyZ} and \texttt{PolyQ}} (Section~\ref{sec:polys}): trimmed coefficient lists with extensionality, commutative ring laws via finite-range convolution sums, integral domain cancellation (\texttt{mul\_eq\_zero}), degree and leading-coefficient formulas, binomial theorem in $\mathbb{Z}[X]$ (\texttt{PolyZ.binomial\_polyZ}), Horner evaluation and composition, linear shifts $f(X+c)$, and multiplicativity of the reciprocal polynomial (\texttt{revPolyZ\_mul}, \texttt{revPolyQ\_mul}).
  \item \textbf{Content and Gauss's Lemma} (Section~\ref{sec:gauss}): canonical content $\operatorname{cont}(f) \in \mathbb{N}$, primitive part $\operatorname{pp}(f)$, the primitive-product theorem (\texttt{gauss\_lemma\_primitive}), full multiplicativity (\texttt{content\_mul}), and $\operatorname{pp}(fg) = \operatorname{pp}(f)\operatorname{pp}(g)$ (\texttt{primPart\_mul}).
  \item \textbf{Embedding, clearing denominators, and transfer} (Sections~\ref{sec:embed}--\ref{sec:irred}): the injective ring homomorphism \texttt{toQ}, canonical primitive representations unique up to sign (\texttt{exists\_primitive\_rep}, \texttt{primitive\_rep\_unique\_up\_to\_sign}), divisibility and factorization transfer (\texttt{gauss\_dvd\_transfer}, \texttt{gauss\_factor\_transfer}), irreducibility transfer (\texttt{gauss\_irred\_transfer}), and the Monic Factorization Theorem (\texttt{monic\_factor\_transfer}).
  \item \textbf{Rational Root Theorem and corollaries} (Section~\ref{sec:rrt}): \texttt{rational\_root\_theorem}, \texttt{monic\_rational\_root\_is\_int}, and \texttt{irrational\_sqrt\_of\_not\_square}.
  \item \textbf{Eisenstein's Criterion and cyclotomic irreducibility} (Section~\ref{sec:eisenstein}): \texttt{eisenstein\_irredZ}, \texttt{eisenstein\_criterion}, linear shift invariance (\texttt{irredQ\_comp\_shift}, \texttt{irredQ\_shiftZ}), reciprocal invariance (\texttt{irredQ\_revPoly}), \texttt{reverse\_eisenstein\_criterion}, and irreducibility of $\Phi_p(X)$ over $\mathbb{Q}$ and $\mathbb{Z}$ for every prime $p$ (\texttt{cyclotomic\_prime\_irredQ}, \texttt{cyclotomic\_prime\_irredZ}).
  \item \textbf{Kernel-verified witnesses} (Section~\ref{sec:witnesses}): concrete irreducibility, rational-root, and content-multiplicativity witnesses verified purely by Lean's kernel without \texttt{native\_decide}.
\end{enumerate}

\section{Elementary Number Theory and List GCD/LCM}\label{sec:nt}

We define a natural number $p$ to be prime (\texttt{IsPrimeNat p}) if $p \ge 2$ and every $d \mid p$ satisfies $d = 1$ or $d = p$. From this definition we prove coprimality when $p \nmid a$ (\texttt{IsPrimeNat.coprime\_of\_not\_dvd}), Euclid's lemma over both $\mathbb{N}$ and $\mathbb{Z}$ (\texttt{IsPrimeNat.dvd\_mul}, \texttt{IsPrimeNat.dvd\_mul\_int}), prime divisibility of powers (\texttt{IsPrimeNat.dvd\_pow}), and the non-divisibility $p^2 \nmid p$ (\texttt{IsPrimeNat.not\_dvd\_sq\_self}). Strong induction on $\mathbb{N}$ yields existence of a prime factor (\texttt{exists\_prime\_dvd}) for every $n \ge 2$, and a classical well-ordering lemma (\texttt{exists\_min\_nat}) extracts minimal counterexamples used in both Gauss's Lemma and Eisenstein's Criterion.

Because Lean~4's core library omits \texttt{Int.gcd}-based list reductions and binomial coefficients, we define:
\begin{itemize}
  \item \texttt{gcdList : List Int -> Nat} recursively by $\operatorname{gcdList}([]) = 0$ and $\operatorname{gcdList}(a :: as) = \gcd(|a|, \operatorname{gcdList}(as))$, proving membership divisibility, the universal property, zero characterization, scaling $\operatorname{gcdList}(c \cdot xs) = |c| \cdot \operatorname{gcdList}(xs)$ (\texttt{gcdList\_map\_mul}), exact division, sign invariance, and reversal invariance.
  \item \texttt{lcmList : List Nat -> Nat} recursively by $\operatorname{lcmList}([]) = 1$ and $\operatorname{lcmList}(d :: ds) = \operatorname{lcm}(d, \operatorname{lcmList}(ds))$, proving positivity for positive lists and membership divisibility.
  \item \texttt{fact} and Pascal's recurrence \texttt{binom}, proving $\binom{n}{k} k!(n-k)! = n!$ (\texttt{binom\_mul\_fact}) and the prime-divisibility theorem:
\end{itemize}

\begin{theorem}[Prime divisibility of binomial coefficients, {\tt IsPrimeNat.dvd\_binom}]
If $p$ is prime and $0 < k < p$, then $p \mid \binom{p}{k}$.
\end{theorem}
\begin{proof}
Since $p \mid p! = \binom{p}{k} k!(p-k)!$, Euclid's lemma gives $p \mid \binom{p}{k}$, $p \mid k!$, or $p \mid (p-k)!$. Every factor of $k!$ and $(p-k)!$ is strictly less than $p$ and hence not divisible by $p$, so $p \mid \binom{p}{k}$.
\end{proof}

\section{Canonical Dense Polynomial Rings \texttt{PolyZ} and \texttt{PolyQ}}\label{sec:polys}

Both $\mathbb{Z}[X]$ and $\mathbb{Q}[X]$ are formalized from scratch using canonical trimmed coefficient lists. For $\mathbb{Z}[X]$, \texttt{trimZ : List Int -> List Int} strips trailing zeros recursively, satisfying:
\[
  (\operatorname{trimZ} xs).\operatorname{getD} i\; 0 = xs.\operatorname{getD} i\; 0, \qquad
  \operatorname{trimZ}(\operatorname{trimZ} xs) = \operatorname{trimZ} xs,
\]
and ensuring that every nonempty trimmed list has a nonzero last entry. The polynomial type \texttt{PolyZ} bundles \texttt{coeffs : List Int} with the proof \texttt{isTrimmed : trimZ coeffs = coeffs}. Consequently, coefficient-wise equality uniquely determines polynomial equality (\texttt{PolyZ.ext}).

\paragraph{Finite-range sums and convolution.}
We build reusable sum libraries \texttt{sumRangeZ} and \texttt{sumRangeQ} over $\{0, \dots, n-1\}$ supporting linearity, negation, scalar distribution, head-splitting, index reversal, single-term extraction, Fubini swap (\texttt{sumRangeZ\_swap}), range extension by zero, and a prime non-divisibility lemma (\texttt{sumRangeZ\_not\_dvd\_of\_unique}): if $d \mid a_i$ for all $i \ne k$ and $d \nmid a_k$, then $d \nmid \sum_{i=0}^{n-1} a_i$.

Polynomial multiplication is defined recursively by shifted addition and proved to satisfy the exact convolution identity
\[
  (fg)_k = \sum_{i=0}^{k} f_i \, g_{k-i}.
\]
From this formula and extensionality, all commutative ring laws follow cleanly: commutativity (by index reversal), associativity (by Fubini swap and reindexing), distributivity, additive/multiplicative identities, scalar compatibility, and the leading-term identity $(fg)_{\deg f + \deg g} = \operatorname{lc}(f)\operatorname{lc}(g)$ with all higher coefficients zero. Because $\mathbb{Z}$ and $\mathbb{Q}$ are integral domains, both \texttt{PolyZ} and \texttt{PolyQ} satisfy:
\[
  fg = 0 \iff f = 0 \lor g = 0, \qquad
  \deg(fg) = \deg(f) + \deg(g) \quad (f, g \ne 0), \qquad
  \operatorname{lc}(fg) = \operatorname{lc}(f)\operatorname{lc}(g).
\]
Here \texttt{natDegree f} is defined as \texttt{f.coeffs.length - 1} (so $\deg(0) = 0$ and for $f \ne 0$, $f_{\deg f} \ne 0$ and $f_i = 0$ for all $i > \deg f$). We also characterize units:
\begin{itemize}
  \item In \texttt{PolyZ}: \texttt{isUnitZ u} $\iff u = 1 \lor u = -1$ (\texttt{PolyZ.isUnitZ\_iff}).
  \item In \texttt{PolyQ}: \texttt{isUnitQ U} $\iff U \ne 0 \land \deg(U) = 0$ (\texttt{PolyQ.isUnitQ\_iff}).
\end{itemize}

\paragraph{Binomial theorem, composition, shifts, and reciprocals.}
By induction on $n$ using Pascal's recurrence, we prove the polynomial binomial theorem (\texttt{PolyZ.binomial\_polyZ}):
\[
  ((X + 1)^n)_k = \begin{cases} \binom{n}{k} & \text{if } k \le n, \\ 0 & \text{if } k > n. \end{cases}
\]
Evaluation (\texttt{evalZ}, \texttt{evalQ}) and composition (\texttt{compZ}, \texttt{compQ}) are defined via Horner's rule, with explicit power-sum expansion (\texttt{evalQ\_eq\_sumRange}), ring homomorphism laws for composition, associativity (\texttt{compZ\_comp}, \texttt{compQ\_comp}), and identity \texttt{compZ f X = f}. Linear shifts $\operatorname{shift}(f, c) = f(X + c)$ satisfy the exact inverse law $\operatorname{shift}(\operatorname{shift}(f, c), -c) = f$ and preserve degree in $\mathbb{Q}[X]$ (\texttt{PolyQ.natDegree\_shiftQ}). Finally, the reciprocal polynomial \texttt{revPoly} (reversing the coefficient list and trimming) satisfies $(\operatorname{revPoly}(f))_i = f_{\deg f - i}$ for $i \le \deg f$ (and $0$ otherwise), is involutive when $f_0 \ne 0$, preserves degree when $f_0 \ne 0$, and is strictly multiplicative:
\[
  \operatorname{revPoly}(fg) = \operatorname{revPoly}(f) \cdot \operatorname{revPoly}(g)
\]
(\texttt{PolyZ.revPolyZ\_mul}, \texttt{PolyQ.revPolyQ\_mul}).

\section{Content, Primitive Part, and Gauss's Lemma}\label{sec:gauss}

For $f \in \mathbb{Z}[X]$, define its canonical non-negative content by $\operatorname{cont}(f) = \operatorname{gcdList}(f.\mathrm{coeffs}) \in \mathbb{N}$. We prove $\operatorname{cont}(0) = 0$, $\operatorname{cont}(f) > 0$ for $f \ne 0$, $\operatorname{cont}(f) \mid f_i$ for all $i$, the universal property $(\forall i, d \mid f_i) \implies d \mid \operatorname{cont}(f)$, homogeneity $\operatorname{cont}(c \cdot f) = |c| \cdot \operatorname{cont}(f)$, sign invariance $\operatorname{cont}(-f) = \operatorname{cont}(f)$, and $\operatorname{cont}(f) = 1$ for every monic $f$.

A polynomial $f \in \mathbb{Z}[X]$ is \emph{primitive} (\texttt{IsPrimitive f}) if $\operatorname{cont}(f) = 1$. Its primitive part \texttt{primPart f} divides every coefficient by $\operatorname{cont}(f)$ (with $\operatorname{pp}(0) = 0$), satisfying $f = \operatorname{cont}(f) \cdot \operatorname{pp}(f)$ and $\operatorname{IsPrimitive}(\operatorname{pp}(f))$ for every $f \ne 0$.

\begin{theorem}[Gauss's Lemma, primitive form, {\tt gauss\_lemma\_primitive}]\label{thm:gauss-prim}
If $f, g \in \mathbb{Z}[X]$ are primitive, then $fg$ is primitive.
\end{theorem}
\begin{proof}
Since $f, g \ne 0$ and \texttt{PolyZ} is an integral domain, $fg \ne 0$ and $\operatorname{cont}(fg) \ge 1$. Suppose for contradiction that $\operatorname{cont}(fg) \ge 2$, and choose a prime $p \mid \operatorname{cont}(fg)$ via \texttt{exists\_prime\_dvd}. Then $p$ divides every coefficient of $fg$. Because $f$ and $g$ are primitive, neither has all coefficients divisible by $p$. By \texttt{exists\_min\_nat}, let $i_0$ be minimal with $p \nmid f_{i_0}$ and $j_0$ be minimal with $p \nmid g_{j_0}$. In the convolution
\[
  (fg)_{i_0 + j_0} = \sum_{i=0}^{i_0 + j_0} f_i \, g_{i_0 + j_0 - i},
\]
every term with $i < i_0$ is divisible by $p$ via $f_i$, every term with $i > i_0$ satisfies $i_0 + j_0 - i < j_0$ and is divisible by $p$ via $g_{i_0 + j_0 - i}$, and the term $i = i_0$ equals $f_{i_0} g_{j_0}$, which is not divisible by $p$ by Euclid's lemma. Hence $p \nmid (fg)_{i_0 + j_0}$ by \texttt{sumRangeZ\_not\_dvd\_of\_unique}, a contradiction.
\end{proof}

\begin{theorem}[Gauss's Lemma, multiplicativity of content, {\tt content\_mul}]
For all $f, g \in \mathbb{Z}[X]$,
\[
  \operatorname{cont}(fg) = \operatorname{cont}(f) \cdot \operatorname{cont}(g).
\]
Moreover, if $f \ne 0$ and $g \ne 0$, then $\operatorname{pp}(fg) = \operatorname{pp}(f) \cdot \operatorname{pp}(g)$ ({\tt primPart\_mul}).
\end{theorem}
\begin{proof}
If either $f = 0$ or $g = 0$, both sides vanish. Otherwise, writing $f = \operatorname{cont}(f)\operatorname{pp}(f)$ and $g = \operatorname{cont}(g)\operatorname{pp}(g)$ gives $fg = (\operatorname{cont}(f)\operatorname{cont}(g))(\operatorname{pp}(f)\operatorname{pp}(g))$. Since $\operatorname{pp}(f)\operatorname{pp}(g)$ is primitive by Theorem~\ref{thm:gauss-prim}, taking content yields $\operatorname{cont}(fg) = \operatorname{cont}(f)\operatorname{cont}(g)$. Canceling the nonzero scalar $\operatorname{cont}(fg)$ coefficient-wise yields $\operatorname{pp}(fg) = \operatorname{pp}(f)\operatorname{pp}(g)$.
\end{proof}

\section{Rational Embedding and Clearing Denominators}\label{sec:embed}

Mapping each integer coefficient to its cast in $\mathbb{Q}$ preserves trimming (\texttt{trimQ\_of\_intCast}) and defines an injective ring homomorphism $\iota = \texttt{toQ} : \mathbb{Z}[X] \hookrightarrow \mathbb{Q}[X]$ (\texttt{toQ\_injective}) preserving zero, one, $X$, constants, addition, negation, subtraction, scalar multiplication, multiplication, powers, composition, linear shifts, reciprocals, degree, and leading coefficients.

Given any $F \in \mathbb{Q}[X]$, \texttt{clearDenom F} computes $d = \operatorname{lcmList}(F.\mathrm{coeffs.map}\; \mathrm{Rat.den}) > 0$ and $h \in \mathbb{Z}[X]$ with $h_i = (d / F_i.\mathrm{den}) \cdot F_i.\mathrm{num}$, proving $d \cdot F = \iota(h)$ (\texttt{clearDenom\_spec}). Dividing $d$ and $\operatorname{cont}(h)$ by $g = \gcd(\operatorname{cont}(h), d)$ gives:

\begin{proposition}[Canonical primitive representation, {\tt exists\_primitive\_rep}, {\tt primitive\_rep\_unique\_up\_to\_sign}]
Every nonzero $F \in \mathbb{Q}[X]$ can be written as
\[
  F = \frac{a}{b} \cdot \iota(f)
\]
with $a \in \mathbb{Z} \setminus \{0\}$, $b \in \mathbb{N}_{>0}$, $\gcd(|a|, b) = 1$, and $f \in \mathbb{Z}[X]$ primitive. If $F = (a_1/b_1)\iota(f_1) = (a_2/b_2)\iota(f_2)$ are two such representations, then either $(a_1, b_1, f_1) = (a_2, b_2, f_2)$ or $(a_1, b_1, f_1) = (-a_2, b_2, -f_2)$.
\end{proposition}

\begin{theorem}[Gauss's divisibility transfer, {\tt gauss\_dvd\_transfer}]
Let $f, g \in \mathbb{Z}[X]$ with $g$ primitive. If $\iota(g) \mid \iota(f)$ in $\mathbb{Q}[X]$, then $g \mid f$ in $\mathbb{Z}[X]$.
\end{theorem}
\begin{proof}
Write $\iota(f) = \iota(g) H$. If $H = 0$, then $f = 0$ and $g \mid 0$. Otherwise write $H = (a/b)\iota(h)$ in canonical primitive form. Injectivity of $\iota$ yields $b \cdot f = a \cdot (gh)$ in $\mathbb{Z}[X]$. Taking content and using $\operatorname{cont}(gh) = 1$ gives $b \cdot \operatorname{cont}(f) = |a|$, so $b \mid |a|$. Since $\gcd(|a|, b) = 1$, we obtain $b = 1$, whence $f = g \cdot (a \cdot h)$.
\end{proof}

\begin{theorem}[Gauss's factorization transfer, {\tt gauss\_factor\_transfer}]
Let $f \in \mathbb{Z}[X]$ be primitive and suppose $\iota(f) = GH$ in $\mathbb{Q}[X]$. Then there exist primitive $g, h \in \mathbb{Z}[X]$ and a nonzero $q \in \mathbb{Q}$ such that $G = q \cdot \iota(g)$, $H = q^{-1} \cdot \iota(h)$, and $f = gh$.
\end{theorem}
\begin{proof}
Write $G = (a_1/b_1)\iota(g_0)$ and $H = (a_2/b_2)\iota(h_0)$ in canonical primitive form. Clearing denominators and using injectivity gives $(b_1 b_2) f = (a_1 a_2)(g_0 h_0)$. Since $f$ and $g_0 h_0$ are primitive, taking content yields $|a_1 a_2| = b_1 b_2$, so $a_1 a_2 = s b_1 b_2$ with $s \in \{1, -1\}$. Setting $(g, h, q) = (g_0, h_0, a_1/b_1)$ when $s = 1$ and $(-g_0, h_0, -a_1/b_1)$ when $s = -1$ gives $q^{-1} = a_2/b_2$, $G = q\iota(g)$, $H = q^{-1}\iota(h)$, and $f = gh$.
\end{proof}

\section{Irreducibility Transfer and Monic Factorization}\label{sec:irred}

We define:
\begin{align*}
  \operatorname{Irred}_{\mathbb{Z}}(f) &:\equiv f \ne 0 \land \neg \operatorname{isUnit}_{\mathbb{Z}}(f) \land \forall g, h,\; f = gh \implies \operatorname{isUnit}_{\mathbb{Z}}(g) \lor \operatorname{isUnit}_{\mathbb{Z}}(h), \\
  \operatorname{Irred}_{\mathbb{Q}}(F) &:\equiv \deg(F) \ge 1 \land \forall G, H,\; F = GH \implies \deg(G) = 0 \lor \deg(H) = 0.
\end{align*}
Notice also that $\operatorname{Irred}_{\mathbb{Q}}(c \cdot F) \iff \operatorname{Irred}_{\mathbb{Q}}(F)$ for every $c \in \mathbb{Q} \setminus \{0\}$ (\texttt{irredQ\_smul\_iff}), hence $\operatorname{Irred}_{\mathbb{Q}}(\iota(f)) \iff \operatorname{Irred}_{\mathbb{Q}}(\iota(\operatorname{pp}(f)))$ for all $f \ne 0$.

\begin{theorem}[Irreducibility transfer, {\tt gauss\_irred\_transfer}]
For any primitive $f \in \mathbb{Z}[X]$ with $\deg(f) \ge 1$,
\[
  \operatorname{Irred}_{\mathbb{Z}}(f) \iff \operatorname{Irred}_{\mathbb{Q}}(\iota(f)).
\]
\end{theorem}
\begin{proof}
($\Rightarrow$) Given $\iota(f) = GH$, \texttt{gauss\_factor\_transfer} produces $f = gh$ with $G = q\iota(g)$ and $H = q^{-1}\iota(h)$. By $\operatorname{Irred}_{\mathbb{Z}}(f)$, one of $g, h$ is $\pm 1$, so the corresponding factor $G$ or $H$ has degree~$0$.

($\Leftarrow$) Clearly $f \ne 0$ and $f \ne \pm 1$ since $\deg(f) \ge 1$. If $f = gh$, then $\operatorname{cont}(g)\operatorname{cont}(h) = \operatorname{cont}(f) = 1$, so both $g$ and $h$ are primitive. Applying $\operatorname{Irred}_{\mathbb{Q}}(\iota(f))$ to $\iota(f) = \iota(g)\iota(h)$, one factor---say $g$---has degree~$0$. Then $g = C(g_0)$ with $|g_0| = \operatorname{cont}(g) = 1$, so $g = \pm 1$ is a unit in $\mathbb{Z}[X]$.
\end{proof}

\begin{corollary}[Monic Factorization Theorem, {\tt monic\_factor\_transfer}]
If $f \in \mathbb{Z}[X]$ is monic and $\iota(f) = GH$ with $G, H \in \mathbb{Q}[X]$ monic, then there exist monic $g, h \in \mathbb{Z}[X]$ such that $f = gh$, $\iota(g) = G$, and $\iota(h) = H$.
\end{corollary}
\begin{proof}
Since $f$ is monic, it is primitive. By \texttt{gauss\_factor\_transfer}, write $f = g_0 h_0$ with $G = q\iota(g_0)$ and $H = q^{-1}\iota(h_0)$. Comparing leading coefficients gives $\operatorname{lc}(g_0)\operatorname{lc}(h_0) = 1$, so $\operatorname{lc}(g_0) = \operatorname{lc}(h_0) = s \in \{1, -1\}$. Since $G$ is monic, $q \cdot s = 1$, hence $q = s$. Setting $(g, h) = (s g_0, s h_0)$ yields monic factors with $f = gh$, $\iota(g) = G$, and $\iota(h) = H$.
\end{proof}

\section{The Rational Root Theorem and Corollaries}\label{sec:rrt}

\begin{theorem}[Rational Root Theorem, {\tt rational\_root\_theorem}]
Let $f \in \mathbb{Z}[X]$, $p \in \mathbb{Z}$, and $q \in \mathbb{N}_{>0}$ with $\gcd(|p|, q) = 1$. If $\operatorname{eval}_{\mathbb{Q}}(\iota(f), p/q) = 0$, then
\[
  p \mid f_0 \qquad \text{and} \qquad q \mid \operatorname{lc}(f).
\]
\end{theorem}
\begin{proof}
Let $n = \deg(f)$. Multiplying $\sum_{i=0}^n f_i (p/q)^i = 0$ by $q^n$ and using injectivity of $\mathbb{Z} \hookrightarrow \mathbb{Q}$ gives
\[
  \sum_{i=0}^{n} f_i \, p^i \, q^{n-i} = 0
\]
in $\mathbb{Z}$. Separating the $i = 0$ term shows $p \mid f_0 q^n$; since $\gcd(|p|, q^n) = 1$, we deduce $p \mid f_0$. Separating the $i = n$ term shows $q \mid f_n p^n$; since $\gcd(q, |p|^n) = 1$, we deduce $q \mid f_n = \operatorname{lc}(f)$.
\end{proof}

Two immediate corollaries are formalized directly:
\begin{itemize}
  \item \textbf{Monic integer roots} (\texttt{monic\_rational\_root\_is\_int}): every rational root $r \in \mathbb{Q}$ of a monic $f \in \mathbb{Z}[X]$ satisfies $r.\mathrm{den} = 1$ and $r.\mathrm{num} \mid f_0$.
  \item \textbf{Irrationality of square roots} (\texttt{irrational\_sqrt\_of\_not\_square}): if $m \in \mathbb{Z}$ is not a perfect square in $\mathbb{Z}$, then $r^2 \ne m$ for every $r \in \mathbb{Q}$ (applied to the monic polynomial $X^2 - m$).
\end{itemize}

\section{Eisenstein's Criterion, Shift Invariance, and Prime Cyclotomics}\label{sec:eisenstein}

We package Eisenstein's conditions for $f \in \mathbb{Z}[X]$ at a prime $p$ into the predicate \texttt{IsEisenstein f p}:
\[
  \text{(1) } \deg(f) \ge 1, \quad
  \text{(2) } p \nmid \operatorname{lc}(f), \quad
  \text{(3) } \forall i < \deg(f),\; p \mid f_i, \quad
  \text{(4) } p^2 \nmid f_0.
\]

\begin{theorem}[Eisenstein's Criterion, {\tt eisenstein\_irredZ}, {\tt eisenstein\_criterion}]
Suppose \texttt{IsEisenstein f p} holds.
\begin{enumerate}
  \item If $f$ is primitive, then $\operatorname{Irred}_{\mathbb{Z}}(f)$.
  \item Without any primitivity hypothesis, $\operatorname{Irred}_{\mathbb{Q}}(\iota(f))$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), suppose $f = gh$ in $\mathbb{Z}[X]$ with both factors non-units. Since $f$ is primitive, both $g$ and $h$ are primitive, so $\deg(g) \ge 1$ and $\deg(h) \ge 1$. From $f_0 = g_0 h_0$, $p \mid f_0$, and $p^2 \nmid f_0$, exactly one of $g_0, h_0$ is divisible by $p$; without loss of generality assume $p \mid g_0$ and $p \nmid h_0$. From $\operatorname{lc}(f) = \operatorname{lc}(g)\operatorname{lc}(h)$ and $p \nmid \operatorname{lc}(f)$, we have $p \nmid \operatorname{lc}(g)$. Let $k$ be the least index with $p \nmid g_k$. Then $k \le \deg(g) < \deg(g) + \deg(h) = \deg(f)$, so $p \mid f_k$. Yet in $f_k = \sum_{i=0}^k g_i h_{k-i}$, every term with $i < k$ is divisible by $p$ while the $i = k$ term is $g_k h_0$, not divisible by $p$---contradicting \texttt{sumRangeZ\_not\_dvd\_of\_unique}.

For (2), since $p \nmid \operatorname{lc}(f) = \operatorname{cont}(f)\operatorname{lc}(\operatorname{pp}(f))$, we have $p \nmid \operatorname{cont}(f)$. Euclid's lemma therefore preserves all four Eisenstein conditions for $\operatorname{pp}(f)$. Applying (1), \texttt{gauss\_irred\_transfer}, and \texttt{irredQ\_iff\_primPart} yields $\operatorname{Irred}_{\mathbb{Q}}(\iota(f))$.
\end{proof}

\paragraph{Shift and reciprocal invariance.}
Because $\operatorname{shiftQ}(-, c)$ and $\operatorname{shiftQ}(-, -c)$ are mutually inverse degree-preserving ring automorphisms of $\mathbb{Q}[X]$, we obtain linear shift invariance (\texttt{irredQ\_comp\_shift}, \texttt{irredQ\_shiftZ}):
\[
  \operatorname{Irred}_{\mathbb{Q}}(F(X + c)) \iff \operatorname{Irred}_{\mathbb{Q}}(F(X)).
\]
Similarly, because \texttt{revPolyQ} is multiplicative and degree-preserving on polynomials with nonzero constant term, we obtain reciprocal invariance (\texttt{irredQ\_revPoly}): for $F_0 \ne 0$, $\operatorname{Irred}_{\mathbb{Q}}(\operatorname{revPolyQ}(F)) \iff \operatorname{Irred}_{\mathbb{Q}}(F)$. Applying Eisenstein's criterion to $\operatorname{revPolyZ}(f)$ yields:

\begin{corollary}[Reverse Eisenstein, {\tt reverse\_eisenstein\_criterion}]
Let $f \in \mathbb{Z}[X]$ with $\deg(f) \ge 1$ and $p$ prime. If $p \nmid f_0$, $p \mid f_i$ for all $0 < i \le \deg(f)$, and $p^2 \nmid \operatorname{lc}(f)$, then $\operatorname{Irred}_{\mathbb{Q}}(\iota(f))$.
\end{corollary}

\begin{theorem}[Irreducibility of prime cyclotomic polynomials, {\tt cyclotomic\_prime\_irredQ}, {\tt cyclotomic\_prime\_irredZ}]
For every prime $p$, the $p$-th cyclotomic polynomial
\[
  \Phi_p(X) = 1 + X + X^2 + \dots + X^{p-1}
\]
is irreducible in both $\mathbb{Q}[X]$ and $\mathbb{Z}[X]$.
\end{theorem}
\begin{proof}
We establish the coefficient-wise identity $(X - 1)\Phi_p(X) = X^p - 1$ (\texttt{X\_sub\_one\_mul\_cyclotomicPrime}). Shifting by $X \mapsto X + 1$ yields $X \cdot \Phi_p(X + 1) = (X + 1)^p - 1$. By the polynomial binomial theorem (\texttt{PolyZ.binomial\_polyZ}), for every $k < p$,
\[
  (\Phi_p(X + 1))_k = \binom{p}{k+1},
\]
and all higher coefficients vanish. Thus $\deg(\Phi_p(X + 1)) = p - 1 \ge 1$, its leading coefficient is $\binom{p}{p} = 1$ (not divisible by $p$), every coefficient for $k < p - 1$ is $\binom{p}{k+1}$ (divisible by $p$ by \texttt{IsPrimeNat.dvd\_binom}), and its constant term is $\binom{p}{1} = p$ (not divisible by $p^2$ by \texttt{IsPrimeNat.not\_dvd\_sq\_self}). Eisenstein's criterion gives irreducibility of $\Phi_p(X + 1)$ over $\mathbb{Q}$, linear shift invariance yields irreducibility of $\Phi_p(X)$ over $\mathbb{Q}$, and \texttt{gauss\_irred\_transfer} yields irreducibility over $\mathbb{Z}$ since $\Phi_p$ is monic.
\end{proof}

\section{Kernel-Verified Concrete Witnesses}\label{sec:witnesses}

All concrete applications in Section~10 of \texttt{GaussEisenstein.lean} are verified purely by Lean's kernel (no \texttt{native\_decide}):
\begin{itemize}
  \item \texttt{witness\_eisenstein\_deg4}: $X^4 + 2X^2 + 6X + 2$ is irreducible over $\mathbb{Q}$ (Eisenstein at $p = 2$).
  \item \texttt{witness\_eisenstein\_deg5}: $X^5 - 6X^3 + 3X + 3$ is irreducible over $\mathbb{Q}$ (Eisenstein at $p = 3$).
  \item \texttt{witness\_x4\_plus\_1\_irredQ}, \texttt{witness\_x4\_plus\_1\_irredZ}: $X^4 + 1$ shifts under $X \mapsto X + 1$ to $X^4 + 4X^3 + 6X^2 + 4X + 2$, which is Eisenstein at $p = 2$; hence $X^4 + 1$ is irreducible over both $\mathbb{Q}$ and $\mathbb{Z}$.
  \item \texttt{witness\_phi5\_irredQ}, \texttt{witness\_phi7\_irredQ}: $\Phi_5(X)$ and $\Phi_7(X)$ are irreducible over $\mathbb{Q}$.
  \item \texttt{witness\_no\_rat\_root\_cubic1}: $X^3 - 3X + 1$ has no rational roots (candidates $\pm 1$ yield $-1$ and $3$).
  \item \texttt{witness\_no\_rat\_root\_cubic2}: $2X^3 + 3X + 1$ has no rational roots (non-monic Rational Root Theorem narrows candidates to $\pm 1, \pm \frac{1}{2}$, all nonzero).
  \item \texttt{cubic23m1\_factorization}, \texttt{witness\_cubic\_23\_m1\_roots}: For $2X^3 + 3X^2 - 1$, we formally prove the exact factorization $(2X - 1)(X + 1)^2$ and prove that $r \in \mathbb{Q}$ is a root if and only if $r = -1$ or $r = \frac{1}{2}$. (This corrects a common misstatement claiming $2X^3 + 3X^2 - 1$ has no rational roots.)
  \item \texttt{witness\_sqrt2\_irrational}: $\forall r \in \mathbb{Q},\; r^2 \ne 2$.
  \item \texttt{witness\_gauss\_content\_mul}, \texttt{witness\_gauss\_primitive\_mul}: For $f = 6X^2 + 9X + 3$ ($\operatorname{cont} = 3$) and $g = 10X + 4$ ($\operatorname{cont} = 2$), $\operatorname{cont}(fg) = 6 = 3 \cdot 2$ and $\operatorname{pp}(f)\operatorname{pp}(g)$ is primitive.
\end{itemize}

\section{Verification and Axiom Audit}\label{sec:audit}

The file \texttt{GaussEisenstein.lean} (4,763 lines, 204,381 bytes) compiles under Lean~4.37.1 (\texttt{arm64-apple-darwin24.6.0}, commit \texttt{6be762c4573d467cf3159beda61a8e74cc269a36}) with zero \texttt{import} statements, exit code~0, zero errors, and zero warnings. A static scan confirms zero occurrences of \texttt{sorry}, \texttt{admit}, \texttt{axiom}, \texttt{native\_decide}, or \texttt{unsafe}.

The ancillary log \texttt{anc/verification.log} records the UTC timestamp, toolchain version, and kernel \texttt{\#print axioms} output for 30 key declarations spanning every section of the formalization. Table~\ref{tab:axioms} summarizes the exact audit results: 29 declarations depend only on the standard Lean axioms \texttt{\{propext, Classical.choice, Quot.sound\}}, and 1 declaration (\texttt{PolyZ.ext}) depends only on \texttt{\{propext, Classical.choice\}}.

\begin{table}[ht]
\centering
\caption{Summary of the 30 kernel-audited declarations recorded in \texttt{anc/verification.log}.}
\label{tab:axioms}
\small
\begin{tabular}{@{}ll@{}}
\toprule
\textbf{Declaration} & \textbf{Axioms used} \\
\midrule
\texttt{GaussEisenstein.exists\_prime\_dvd} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.IsPrimeNat.dvd\_binom} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyZ.ext} & \texttt{propext, Classical.choice} \\
\texttt{GaussEisenstein.PolyZ.mul\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyZ.mul\_eq\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyZ.natDegree\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyZ.binomial\_polyZ} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyZ.revPolyZ\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyQ.ext} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyQ.mul\_eq\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyQ.natDegree\_shiftQ} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.PolyQ.revPolyQ\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.gauss\_lemma\_primitive} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.content\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.primPart\_mul} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.toQ\_injective} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.exists\_primitive\_rep} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.primitive\_rep\_unique\_up\_to\_sign} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.gauss\_dvd\_transfer} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.gauss\_factor\_transfer} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.gauss\_irred\_transfer} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.monic\_factor\_transfer} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.rational\_root\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.monic\_rational\_root\_is\_int} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.irrational\_sqrt\_of\_not\_square} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.eisenstein\_irredZ} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.eisenstein\_criterion} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.irredQ\_comp\_shift} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.reverse\_eisenstein\_criterion} & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{GaussEisenstein.cyclotomic\_prime\_irredQ} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

\section*{AI Disclosure}
This manuscript and its accompanying Lean~4.37.1 formalization (\texttt{GaussEisenstein.lean}) were produced by Google Gemini (Antigravity) and machine-checked by the Lean~4.37.1 kernel (Lean FRO), with human contribution and submission sponsorship by Jaden Wong. No human authorship is claimed for the generated proof scripts or expository prose; formal correctness is guaranteed exclusively by the Lean~4.37.1 type checker as documented in \texttt{anc/verification.log}.

\end{document}